\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.06in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{135C65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A lower bound of 0.458 for Bloch's constant by five-dimensional coefficient refinement},pdfauthor={PeiFeng Zeng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\code}[1]{\texttt{\small #1}}
\numberwithin{equation}{section}
\title[Five-dimensional refinement for Bloch's constant]{A lower bound of 0.458 for Bloch's constant\\ by five-dimensional coefficient refinement}
\author{PeiFeng Zeng}
\address{Hunan University of Technology, Zhuzhou, Hunan, China}
\date{December 23, 2026}
\begin{document}
\begin{abstract}
Every holomorphic function $f$ on the unit disk with $|f'(0)|=1$ maps
some open subset bijectively onto an open disk of radius $229/500=0.458$.
In particular, the classical Bloch constant satisfies $B\ge 0.458$.
We refine Tiruviluamala's five-dimensional certificate for $0.4530$,
retaining its 176 boundary estimates. Twelve additional linear constraints
on the second, third and fourth Taylor coefficients of the normalized
derivative exclude 2,102 boxes. For each of the 19,211 surviving boxes,
we fix one disk center and certify its distance from the image boundary
by varying the supporting direction along the circle. A Lean 4 proof
checks 1,618,551 arcs and establishes the conclusion at the stated radius,
not just at every smaller radius.
\end{abstract}
\maketitle
\section{Result and method}
Write $D(a,s)=\{z\in\C:|z-a|<s\}$ and $\D=D(0,1)$. A disk is
\emph{schlicht} for $f$ if it lies in the image of an open subset of $\D$ on
which $f$ is injective. Denote the supremum of the radii of such disks by
$b(f)$. The classical Bloch constant is the infimum of $b(f)$ over functions
holomorphic on $\D$ with $f'(0)=1$; see \cite{Bloch,Landau}. Multiplying the
range by a scalar of modulus one does not change $b(f)$.

\begin{theorem}\label{main}
Let $f:\D\to\C$ be holomorphic with $|f'(0)|=1$. There are $c\in\C$ and an
open set $U\subseteq\D$ such that $f$ is injective on $U$ and
\[
 f(U)=D(c,R),\qquad R=\frac{229}{500}=0.458.
\]
In particular $B\ge R$.
\end{theorem}

The inequality $b(f)\ge R$ by itself only guarantees disks of all smaller
radii. We obtain the disk at $R$ for a normalized class and then transfer
it without taking a limit of centers. The theorem does not identify the
optimal constant.

\paragraph{Relation to previous work.}
Wikstr\"om \cite{Wikstrom} used interval arithmetic to obtain
$B\ge\sqrt3/4+0.0153$. We build on Du's analytic reduction and fixed-point
verification at $0.452015$ \cite{Du}. The earlier recentering argument
\cite{Zeng} gave $0.4528$ using Du's 223 affine lower bounds. Here the
initial subdivision, 176 boundary rows and 76 coefficient constraints
come instead from Tiruviluamala's five-dimensional certificate for
$0.4530$ \cite{Tiru}. The five coordinates are not new to this paper.

The gain of $1/200$ over $0.4530$ comes from refining that certificate.
The new constraints discard boxes that cannot contain the coefficients of
a normalized map. Subdividing the remaining boxes lets us choose a different
center on each child. The supporting direction may change from arc to arc,
but a single center must work around the whole circle. Only the resulting
inequalities, not the numerical search, enter the proof.

\section{Normalization and a univalent disk}\label{normalization}
Call a holomorphic map $G$ normalized if
\begin{equation}\label{class}
 G(0)=0,\qquad G'(0)=1,\qquad (1-|z|^2)|G'(z)|\le 1\quad(z\in\D).
\end{equation}
Write $G'(z)=1+\sum_{k\ge1}c_k z^k$. For $z=t e^{i\phi}$ compare
$\re G'(z)$ with $(1-t^2)^{-1}=1+t^2+O(t^4)$. Choosing $\phi$ so that
$c_1e^{i\phi}=|c_1|$, dividing the excess over one by $t$ and letting
$t\downarrow0$ gives $c_1=0$. Repeating at order two gives $|c_2|\le1$.
For $k\ge 1$, Cauchy's estimate at $t=\sqrt{k/(k+2)}$ implies
\begin{equation}\label{cauchy}
 |c_k|\le B_k:=\sqrt{\frac{(k+2)^{k+2}}{4k^k}}<\frac e2(k+2),
 \qquad B_4=\frac{27}{4}.
\end{equation}
The rotation $G(z)\mapsto e^{-i\phi}G(e^{i\phi}z)$ multiplies $c_k$ by
$e^{ik\phi}$. We may take $c_2\in[-1,0]$. The rotation by $\pi$ and the
reflection $G(z)\mapsto\overline{G(\bar z)}$ then allow us to arrange
$\re c_3,\im c_3\ge0$. These operations preserve radii and injectivity.

\begin{lemma}\label{injective}
Put $r=1/\sqrt3$. A normalized map is injective on $\overline{D(0,r)}$.
For $\Omega=G(D(0,r))$ one has $\partial\Omega=G(\partial D(0,r))$.
\end{lemma}
\begin{proof}
We include the argument underlying the distortion estimate of Bonk
\cite{Bonk}. For $|u|=1$, let
\[
 g(w)=\left(\frac{3+w}{4}\right)^2 G'\left(\frac{u\sqrt3(1-w)}4\right).
\]
The function is holomorphic near $\overline{\D}$. On $|w|=1$ we have
$|(3+w)/4|^2=1-|\sqrt3(1-w)/4|^2$, so $|g|\le1$ there.
Moreover $g(1)=1$ and $g'(1)=1/2$ since $c_1=0$. Thus $g$ is a nonconstant
self-map of $\D$. Schwarz--Pick applied at $w$ and real $s\uparrow1$ gives
\[
 \frac{|1-g(w)|^2}{1-|g(w)|^2}\le \frac12\frac{|1-w|^2}{1-|w|^2},
\]
because $(1-|g(s)|^2)/(1-s^2)\to1/2$. At $w=1-4t/\sqrt3$ with $0<t<r$
the right side is less than one. Hence $\re g(w)>0$ and $\re G'(ut)>0$.
For distinct $z_1,z_2$ in the closed disk the segment between them, apart
from its endpoints, lies in the open disk. Consequently
\[
 \re\frac{G(z_2)-G(z_1)}{z_2-z_1}
 =\int_0^1\re G'((1-t)z_1+t z_2)\,dt>0.
\]
By compactness and continuity $\overline\Omega=G(\overline{D(0,r)})$.
Since $\Omega$ is open, injectivity on the closure gives the boundary identity.
\end{proof}

\section{Dual inequalities and the fourth coefficient}\label{duals}
For $H(z)=e^{-i\theta}G(e^{i\theta}z)$ set $d_k=e^{ik\theta}c_k$.
A row is a finite list of triples $(\lambda_j,z_j,u_j)$ with
$\lambda_j\ge0$, $|z_j|<1$, $|u_j|\le1$. Define
\[
 A=\sum_j\lambda_j\bigl(1-(1-|z_j|^2)\re u_j\bigr),\qquad
 s_k=\sum_j\lambda_j(1-|z_j|^2)u_j z_j^k.
\]
Use $(1-|z_j|^2)\re(u_jH'(z_j))\le 1$ from \eqref{class}. Multiplying
by $\lambda_j$, summing and moving the constant terms to the right gives
\begin{equation}\label{dual}
 \sum_{k\ge2}\re(s_kd_k)\le A.
\end{equation}
All series here converge absolutely by \eqref{cauchy}.

\begin{lemma}\label{minorant}
Let $|v|\le1$, $h_k=r^{k+1}/(k+1)$ and $a_k=s_k+v h_k$. For any complex
$\alpha_2,\alpha_3,\alpha_4$ and bounds $|d_k|\le M_k$ for $2\le k\le4$,
\begin{align}
 \re(vH(r))&\ge E+\sum_{k=2}^4\re(\alpha_k d_k),\label{plane}\\
 E&=r\re v-A-\sum_{k=2}^4|a_k-\alpha_k|M_k
             -\sum_{k\ge5}|a_k|B_k.\notag
\end{align}
\end{lemma}
\begin{proof}
Integrating the series for $H'$ gives $H(r)=r+\sum_{k\ge2}h_kd_k$.
Adding $\sum_{k\ge2}\re(s_kd_k)-A\le0$ to $\re(vH(r))$ therefore gives
the lower bound $r\re v-A+\sum_{k\ge2}\re(a_kd_k)$. Split off the three
terms $\re(\alpha_kd_k)$ and bound the residual by the triangle inequality.
\end{proof}

In particular, taking $\alpha_4=0$ charges the entire fourth mode to the
constant. Retaining it instead charges only $|a_4-\alpha_4|M_4$ and lets us
minimize the linear part on the actual box. Setting $v=0$ gives a necessary
inequality on the coefficients, called a \emph{cap}: the right side of
\eqref{plane} must be nonpositive. We may decrease $E$ to any certified
lower bound. We may also conjugate the sample points, directions, $v$ and
the $\alpha_k$ simultaneously, since the resulting row satisfies the same
hypotheses. These operations do not change the coefficients of $G$.

\paragraph{Two preliminary rows.}
Before fixing the phases, choose $\theta$ so $s_3d_3=|s_3||c_3|$. For a row
with $s_3\ne0$, \eqref{dual} implies
\[
 |c_3|\le\frac{A+|s_2|+\sum_{k\ge4}|s_k|B_k}{|s_3|}.
\]
For the cubic witness the checked numerator is at most $8344300950/Q$
and the denominator is at least $2532498249/Q$, where $Q=2^{36}$.
Since $100\cdot8344300950<331\cdot2532498249$, we may use
\[
 M_2=1,\qquad M_3=331/100,\qquad M_4=27/4
\]
in Lemma~\ref{minorant}.
For the origin row take $v=1$ and $\alpha_4=0$. In units of $1/Q$ the
certified constant is $31006420470$ and the upper bounds on
$|\alpha_2|,|\alpha_3|$ are $1390479197$ and $66$. Hence
\[
 Q\re H(r)\ge 31006420470-1390479197-\lceil 66\cdot331/100\rceil
 =29615941054.
\]
We use the weaker estimate, uniform in $\theta$,
\begin{equation}\label{origin}
 \re H(r)\ge\rho:=27487790694/2^{36}>0.
\end{equation}
Consequently $D(0,\rho)\subseteq\Omega$: the origin is inside $\Omega$ and
by Lemma~\ref{injective} no radius shorter than $\rho$ can reach its boundary.

\paragraph{New separating rows.}
We retain 76 caps from \cite{Tiru} and append twelve. With zero-based
indexing within the cap list, rows 76--82 use paired samples
$(\lambda,z,u)$ and $(\lambda,-z,u)$. Their odd moments vanish, leaving
constraints on $c_2$ and $c_4$ independent of $c_3$. Rows 83--84 retain the
cubic term and target neighborhoods of $c_2=-0.96985$, $c_3=0.8408$,
$\im c_4=\pm3.377$. Rows 85--87 separate three remaining boxes. The
twelve rows use 1,444 samples. In the saved subdivision these three
groups account respectively for $2{,}045$, $54$ and $3$ exclusions.

We sampled finitely many pairs $(z,u)$ and fitted a trial polynomial $P$
for $G'$ by minimizing the maximum of $(1-|z|^2)\re(uP(z))-1$ over the
sample. This is a linear program: the unknowns are
the real and imaginary parts of the free coefficients and a common upper
bound on the excess. Nonnegative dual weights suggested candidate rows.
The search region and the truncation do not enter \eqref{dual}. Each
rounded row is checked again with its tail, so the inequality holds even
outside the box used to find it.

\section{From boxes to disks}\label{boxes}
With $b=\lceil331Q/100\rceil/Q$, the root box is
\[
 [-1,0]\times[0,b]^2\times[-27/4,27/4]^2
\]
in coordinates $(c_2,\re c_3,\im c_3,\re c_4,\im c_4)$. Splitting a
coordinate at an interior point gives two closed boxes whose union is the
parent. An exclusion requires either that the box lie strictly outside
$|c_3|\le b$, or that the minimum of some cap's right side at $\theta=0$
be strictly positive. A real affine expression on a box is minimized by
selecting the lower or upper endpoint according to each coefficient's sign.

\paragraph{An explicit exclusion.}
For example, set $x=\re c_4$ and $y=\im c_4$. Cap 76 (row 252 of the
combined table) gives, after multiplying by $Q$,
\begin{equation}\label{example}
 -36888216310-4698761789c_2-6446171533x-2062533377y\le 0.
\end{equation}
The leaf \code{box3\_6} in \code{Bloch/Boxes/B0003.lean} has upper endpoints
\[
 (c_2^+,x^+,y^+)=(-15/16,-2619/512,-27/16).
\]
All three multipliers are negative, so the minimum occurs at these endpoints.
Multiplying the minimum by 512 gives
\begin{align*}
 &480\cdot4698761789+2619\cdot6446171533\\
 &\qquad+864\cdot2062533377-512\cdot36888216310=2033190990655>0.
\end{align*}
Thus \eqref{example} excludes the entire box, independently of $c_3$.
Rounding each product down separately still gives a positive integer
lower bound of $3971076152$ before multiplication by 512.

\paragraph{One center per surviving box.}
For a surviving box $X$ choose $w$ with $|w|<\rho$. Fix a boundary row
on an arc and put
\begin{equation}\label{arc}
 L(\theta)=E+\sum_{k=2}^4\re(\alpha_k c_k e^{ik\theta})
             -\re(v e^{-i\theta}w).
\end{equation}
Indeed, $|G(re^{i\theta})-w|\ge\re(v(H(r)-e^{-i\theta}w))\ge L(\theta)$
by $|v|\le 1$ and Lemma~\ref{minorant}. If $U_k$ bounds $|c_k|$ on $X$, then
\[
 |L''(\theta)|\le K_X:=|w|+\sum_{k=2}^4 k^2 |\alpha_k|U_k.
\]
The $U_k$ may be computed using the maximum absolute value of each real
coordinate and the Euclidean norm of the resulting pair.

\begin{lemma}\label{arc-test}
Let $\delta\in(0,\pi/2)$ be the angular length of an arc, and let $l_0,l_1$
be lower bounds for \eqref{arc} at its endpoints, each valid on $X$. Then
throughout the arc,
\[
 L(\theta)\ge\min(l_0,l_1)-\frac{K_X}{2}\frac{1-\cos\delta}{1+\cos\delta}.
\]
\end{lemma}
\begin{proof}
For fixed true coefficients, the error below the linear interpolant is at
most $K_X t(\delta-t)/2$ at distance $t$ from the first endpoint. Indeed,
subtract the interpolant and add this quadratic to get a concave function
vanishing at both ends. The loss is at most $K_X\delta^2/8$; use
$\delta/2\le\tan(\delta/2)$ and the half-angle identity. This argument
never differentiates a minimum over coefficients or a maximum over rows.
\end{proof}

\newpage
The ordered grid consists of
\[
 i^q\frac{360+ij}{360-ij},\qquad 0\le q<4,\quad 0\le j<360,
\]
followed by the starting point. Thus $\cos\delta$ is a rational dot product.
The test checks a forward span of fewer than 360 steps and a dot product
strictly between zero and one. The lifted angular span is less than $\pi$
(each step is at most $2/360$ radians), so the positive dot product gives
$\delta<\pi/2$. At each endpoint we minimize \eqref{arc} over $X$ separately.
The row can change between arcs, but the center cannot.

\begin{proposition}[Finite certificate]\label{finite}
Every normalized map in the phase convention of Section~\ref{normalization}
belongs to a surviving box. For every such box the certificate supplies
$|w|<\rho$ and consecutive arcs covering all 1,440 grid steps on which the
lower bound in Lemma~\ref{arc-test} is at least $R$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
The finite checks are described in Section~\ref{check}. The root contains
the five coordinates by Section~\ref{duals}. At a split we combine the
proofs on the two child boxes. The strict tests exclude no admissible map.
At each remaining leaf, the first arc starts at zero, each new start is the
preceding end, and the last end is 1,440. The checked endpoint minima minus
the rounded-up interpolation charge meet the target on each arc. Induction
on the subdivision tree proves the proposition.
\end{proof}

By \eqref{origin}, $w\in\Omega$. Proposition~\ref{finite} places the entire
boundary of $\Omega$ at distance at least $R$ from $w$. A segment from $w$
to a point of $D(w,R)$ cannot cross that boundary. Thus $D(w,R)\subseteq
\Omega$. Its preimage in $D(0,r)$ is open, and Lemma~\ref{injective} gives
injectivity there. Undoing the phase changes preserves the conclusion.

\section{Transfer to the exact radius}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $m(z)=(1-|z|^2)|f'(z)|$. If $m\le1$, then
$G=(f-f(0))/f'(0)$ satisfies \eqref{class} and the range change preserves
radii. Otherwise fix $a\in\D$ with $m(a)>1$. For $s<1$ sufficiently close
to one, $h(z)=f(sz)$ satisfies $(1-|a|^2)|h'(a)|>1$. Its weighted derivative
is continuous on $\overline\D$, vanishes on the boundary and has maximum
$M>1$ at some $b\in\D$. Set
\[
 \phi_b(z)=\frac{b+z}{1+\bar b z},\qquad
 G(z)=\frac{h(\phi_b(z))-h(b)}{(h\circ\phi_b)'(0)}.
\]
The identity $(1-|z|^2)|\phi_b'(z)|=1-|\phi_b(z)|^2$ gives \eqref{class}.
Undoing the changes of variables produces a schlicht disk for $f$ of radius
$MR>R$, since $z\mapsto s\phi_b(z)$ is injective and open. In either case
intersect the injectivity domain with the preimage of the open disk of
radius $R$ at the same center. The image is then exactly that disk.
\end{proof}

\section{Finite arithmetic and verification}\label{check}
\paragraph{How the partition was refined.}
For a trial center we chose the best row on each arc, allowing conjugation,
and bisected arcs near the target. Fixing the rows and estimated losses,
we maximized $t$ over $t,\re w,\im w$ subject to two linear constraints
per arc, one at each endpoint $\theta$:
\[
 t+\re(v e^{-i\theta}w)\le m_X(\theta)-p.
\]
Here $m_X$ is the box minimum before the center term and $p$ the estimated
loss. We updated both at the new center. If the search failed we split a
coordinate, favoring large products of width and absolute slope in active
constraints. The checker recomputes the loss using the rounded center.

\newpage
\paragraph{Comparison at the new radius.}
Of the 1,540 covered leaves of \cite{Tiru}, 1,240 are split further, four
are excluded directly, and 296 remain covered without subdivision. Of
those 296, 194 use a different center. The original certificate does not
pass the test at $R$: on one arc from grid index 0 to 66 the original
integer checker gives a deficit of $337835358$ units of $1/Q$. This is a
failure of that witness, not an obstruction to another choice of centers.

\paragraph{Row arithmetic.}
Sample data and reported coefficients use scale $Q$ and internal arithmetic
uses $S=2^{68}$. The cubic witness uses moments through order 112; the
other 265 rows use order 192. Powers are accumulated in blocks of eight.
For a sample with $|z_j|\le t<1$ the tail is bounded using \eqref{cauchy} and
\[
 \sum_{k>K}(k+2)t^k=t^{K+1}\frac{K+3-(K+2)t}{(1-t)^2}.
\]
Multiply by $\lambda_j(1-|z_j|^2)$ and the upper bound $1.359140915$ for $e/2$. For the
objective tail use $(k+2)/(k+1)\le(K+3)/(K+2)$ for $k>K$ and sum the
geometric series in $r$. The checker subtracts the accumulated error from
the constant. For mode four it subtracts the proposed linear coefficient
before bounding the residual, as in Lemma~\ref{minorant}. The other retained
modes use the bounds $1$ and $331/100$ to charge coefficient roundoff.
The soundness lemmas justify these operations for the exact complex series.

\paragraph{Geometry arithmetic.}
The centers and box endpoints have denominator $Q$. The checker rounds
the real and imaginary parts of the grid powers down at scale $S$ and
forms the five real slopes at scale $Q$. It minimizes each linear term,
rounds down, and subtracts respectively $2,7,7,14,14$ units of $1/Q$
to account for errors in the slopes. It rounds the subtracted center
contribution upward. The chord penalty in Lemma~\ref{arc-test} is rounded
up at scale $Q$ and the integer target is $\lceil229Q/500\rceil=31473520346$.

\paragraph{One arc in the certificate.}
The leaf \code{box0\_13} in \code{Bloch/Boxes/B0000.lean} uses the center
\[
 Qw=-732962690-7117694236i.
\]
Its first arc refers to \code{arc202} in \code{Bloch/Tiles/T000.lean}.
The pair $(0,12639)$ encodes the start and the remaining data:
$12639=512\cdot24+2\cdot175+1$. Thus the arc ends at 24 and uses the
conjugate of boundary row 175. The grid gives $\tan(\delta/2)=24/360$.
In units of $1/Q$, the two endpoint lower bounds are $32472934910$ and
$33738354452$, and the curvature bound is $47021956285$. The test is
\[
 32472934910-\left\lceil\frac{47021956285}{450}\right\rceil
 =32368441673\ge31473520346.
\]
The next arc starts at 24 with the same center. The 104th ends at 1,440.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Object in the Lean certificate & Count\\
\midrule
Boundary rows, pruning rows, origin row & $176+88+1$\\
Samples in these rows & 24,160\\
Covered leaves & 19,211\\
Distinct centers among these leaves & 18,738\\
Excluded by the cubic bound & 8\\
Excluded by the original 76 caps & 10,593\\
Excluded by the 12 new caps & 2,102\\
Arc occurrences in covered leaves & 1,618,551\\
Distinct shared arc records & 28,708\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\section{Formal proof and reproducibility}\label{formal}
\paragraph{Shared arc data.}
The endpoints, row and conjugation bit determine the slopes and the factor
$(1-\cos\delta)/(2(1+\cos\delta))$ in Lemma~\ref{arc-test}. We store these
data once per distinct record. Each use still requires a check with the
given box, center and curvature bound.

In \code{Bloch/ArcCache.lean} each record carries a proof of its data.
The lemma \code{test\_eq} identifies the test with \code{checkSingleArc};
\code{chain\_ok} recovers the full check by induction, including adjacency
and the final index. For corners $l,h$, \code{Covered} asserts that some
tree passes the checker on $[l,h]$. The lemma \code{Cache.leaf} supplies
such a tree, and \code{joinChecked} combines two trees at a split.
The finite tests use \code{decide +kernel}.

\paragraph{Source and audit.}
The \href{https://github.com/AmiyaRabbit123/bloch-constant-458/tree/00f1e91845b6fb762ab808427db4e8c5d09b11bf}{verified source}
contains 1,601 proof and audit modules, including 89 row, 75 shared-data
and 1,417 subtree modules. The proof never imports the two placeholders
in the separate specification \code{Challenge.lean}. The original 1,525
modules are archived separately. In a fresh checkout with Lean and Mathlib
4.36.0, run:
\begin{verbatim}
git switch --detach 00f1e91845b6fb762ab808427db4e8c5d09b11bf
lake exe cache get
lake build AxiomAudit
lake env lean AxiomAudit.lean
\end{verbatim}
The audit lists only \code{propext}, \code{Classical.choice} and
\code{Quot.sound} for both \code{C57a.bloch\_458} and
\code{C57a.bloch\_endpoint}. The latter states the image equality in
Theorem~\ref{main} directly.
In \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/51270759764}{Palomar run 51270759764},
both statements matched the specification, and Lean's kernel and the
independent checker \code{con-ron} accepted the proof.

\paragraph{Integer replay.}
The command \code{python -I -B integer/check.py 0.458} checks a separate
witness with 1,618,534 arcs. The Lean proof uses 17 further subdivisions
for the chord test and does not depend on Python.

\paragraph{Attribution.}
We adapted the proofs of \cite{Du,Zeng} and the tree and dual data of
\cite{Tiru}. The proof package retains the CC BY-NC-SA 4.0 license and the
upstream MIT notice. OpenAI Codex assisted with the arguments, certificate
search, programming, verification and writing.

\end{document}